\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\PP}{\mathcal P}
\newcommand{\hT}{h_T}
\newcommand{\hB}{h_B}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\title{Lattice paths between two boundaries: a proof of a conjecture of Elizalde and Rubey on bottom and left contacts}
\hypersetup{pdftitle={Lattice paths between two boundaries: a proof of a conjecture of Elizalde and Rubey on bottom and left contacts},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 3, 25 December 2026}
\maketitle
\begin{abstract}
Let $T$ and $B$ be two lattice paths with north and east steps that touch only at the origin and at their common endpoint. Elizalde and Rubey conjectured that the number of paths between $B$ and $T$ with $i$ bottom contacts and $j$ left contacts depends only on $i+j$ if and only if $T=N^nE^n$ and $B=(EN)^n$, or $T=(NE)^n$ and $B=E^nN^n$, for some $n$. We prove this conjecture. We first deduce it from known theorems on Tutte polynomials of lattice path matroids, and then we give a self-contained proof, which is formalized in Lean~4.
\end{abstract}

\section{Introduction}
We consider lattice paths that start at the origin and have steps $N=(0,1)$ and $E=(1,0)$. Let $T$ and $B$ be two such paths with the same endpoint $(s,n)$, where $T$ is weakly above $B$, and let $\PP(T,B)$ be the set of the paths from the origin to $(s,n)$ that are weakly below $T$ and weakly above $B$. For $P\in\PP(T,B)$ let $b(P)$ and $t(P)$ be the numbers of $E$ steps that $P$ shares with $B$ and with $T$ (bottom and top contacts), and let $\ell(P)$ and $r(P)$ be the numbers of $N$ steps that $P$ shares with $T$ and with $B$ (left and right contacts). Elizalde and Rubey \cite{er} proved that $(b,t)$ and $(t,b)$ have the same joint distribution over $\PP(T,B)$, and that $(b,\ell)$ and $(t,r)$ have the same joint distribution. They stated two conjectures on the regions in which more is true. The second one is \cite[Conjecture~6.7]{er}, which is the following statement.

\begin{theorem}\label{thm:main}
Suppose that $T$ and $B$ touch only at the origin and at their common endpoint. Then the number of paths in $\PP(T,B)$ with $i$ bottom contacts and $j$ left contacts depends only on $i+j$ if and only if $T=N^nE^n$ and $B=(EN)^n$, or $T=(NE)^n$ and $B=E^nN^n$, for some $n$.
\end{theorem}

For example, for $T=NNEE$ and $B=ENEN$ there are five paths $P$, and $\sum_Pu^{b(P)}v^{\ell(P)}=u^2+uv+v^2+u+v$.

In Section~\ref{sec:lit} we deduce Theorem~\ref{thm:main} from theorems of Bonin, de Mier, and Noy. The main one is the theorem of de Mier \cite{thesis} that generalized Catalan matroids are determined by their Tutte polynomials. We did not find this deduction in the literature. In Section~\ref{sec:proof} we give a proof that uses less, and in Section~\ref{sec:lean} we describe its formalization in Lean.

The other conjecture, \cite[Conjecture~6.6]{er}, says that for $T$ and $B$ as in Theorem~\ref{thm:main} four equidistribution statements are each equivalent to the condition that $T=(NE)^n$ or $B=(EN)^n$. As explained in \cite{er}, only one implication is open: if $(b,\ell)$ and $(b,t)$ have the same joint distribution, then $T=(NE)^n$ or $B=(EN)^n$. This implication is proved in \cite{equi}.

\section{The rank function}\label{sec:rank}
Let $m=s+n$. We may assume $m\ge2$, since for $m=0$ Theorem~\ref{thm:main} is trivial and for $m=1$ the paths $T$ and $B$ have a common step, so that one of the numbers for $i+j=1$ is $1$ and another one is $0$. We identify a path with the set of the positions of its $N$ steps, which is a subset of $\{1,\dots,m\}$. The set $\PP(T,B)$ is the set of bases of a matroid $M[T,B]$ on $\{1,\dots,m\}$, which is called a lattice path matroid \cite{bmn}. Its rank function is
\[
 r(A)=\max_{P\in\PP(T,B)}|P\cap A|\qquad(A\subseteq\{1,\dots,m\}).
\]
By \cite[Theorem~5.4]{bmn} the statistics $\ell$ and $b$ are the internal and the external activity. So $\sum_Pv^{\ell(P)}u^{b(P)}$ is the Tutte polynomial of $M[T,B]$ at $(v,u)$, and the expansion of the Tutte polynomial as a sum over all sets gives
\begin{equation}\label{eq:rank}
 \sum_{P\in\PP(T,B)}(1+Y)^{b(P)}(1+X)^{\ell(P)}=\sum_{A\subseteq\{1,\dots,m\}}X^{n-r(A)}\,Y^{|A|-r(A)}.
\end{equation}
Let $N(a,c)$ be the number of sets $A$ with $n-r(A)=a$ and $|A|-r(A)=c$.

\begin{lemma}\label{lem:N}
Suppose that the number of paths in $\PP(T,B)$ with $i$ bottom contacts and $j$ left contacts depends only on $i+j$. Then $m=2n$, and
\[
 N(a,c)=N(0,a+c)=\binom{2n}{n+a+c}-\binom{2n}{n+a+c+2}\qquad(a,c\ge0).
\]
\end{lemma}
\begin{proof}
We have $\ell(T)=n$ and $b(B)=s$. By assumption there are paths $P$ and $Q$ with $b(P)=b(T)+n$ and $\ell(Q)=s+\ell(B)$. So $n\le s$ and $s\le n$, and $m=2n$.

Let $g_k$ be the number of paths with $k$ bottom contacts and no left contacts, and let $f(u)=\sum_kg_ku^{k+1}$. By assumption
\[
 (u-v)\sum_Pu^{b(P)}v^{\ell(P)}=\sum_kg_k(u-v)\sum_{i+j=k}u^iv^j=f(u)-f(v).
\]
We put $u=1+Y$ and $v=1+X$, and we use \eqref{eq:rank}. The right-hand side has no monomial that contains both $X$ and $Y$. The coefficient of $X^{a+1}Y^{c+1}$ on the left-hand side is $N(a+1,c)-N(a,c+1)$. So $N(a+1,c)=N(a,c+1)$ for all $a,c\ge0$, and the first equation follows.

For $d\ge0$ the sets with $n+d$ elements are the sets with $|A|-r(A)=(n-r(A))+d$, so $\sum_{a\ge0}N(a,a+d)=\binom{2n}{n+d}$. Since $N(a+1,a+1+d)=N(a,a+d+2)$, we get $\binom{2n}{n+d}-N(0,d)=\binom{2n}{n+d+2}$.
\end{proof}

\section{A proof from the literature}\label{sec:lit}
A generalized Catalan matroid is a matroid $M[T,B]$ where $B$ is the lowest path $E^sN^n$.

The \emph{if} part of Theorem~\ref{thm:main} is known. For $T=(NE)^n$ and $B=E^nN^n$ with $n\ge1$ it follows from the formula for the Tutte polynomial of the Catalan matroid $M_{n+1}$ \cite[Corollary~5.8]{bmn}. The upper boundary of $M_{n+1}$ is the path $(EN)^{n+1}=E(NE)^nN$. The first step then is a loop and the last step is an isthmus, and they contribute only a factor $xy$ to the Tutte polynomial. The reflection in the line $y=x$ exchanges $N$ and $E$, the two boundaries, and the statistics $b$ and $\ell$. So the statement also holds for $T=N^nE^n$ and $B=(EN)^n$.

For the \emph{only if} part, let $T$ and $B$ be as in the theorem, and suppose that the number of paths depends only on $i+j$. By Lemma~\ref{lem:N} the Tutte polynomial of $M[T,B]$ is determined by $n$. So it is the Tutte polynomial of $M[(NE)^n,E^nN^n]$, which is a generalized Catalan matroid. By \cite[Theorem~8.12]{thesis} the two matroids are isomorphic. The matroid $M[T,B]$ is connected, because $T$ and $B$ touch only at their ends \cite[Theorem~3.5]{bm}. By \cite[Theorem~5.6]{bm} the boundaries of a connected lattice path matroid are determined by the matroid up to a rotation by $180^\circ$. The rotation maps the pair $((NE)^n,E^nN^n)$ to the pair $(N^nE^n,(EN)^n)$. This proves Theorem~\ref{thm:main}.

\section{A self-contained proof}\label{sec:proof}
We now prove the \emph{only if} part again, with \eqref{eq:rank} and the \emph{if} part, but without the three theorems from \cite{thesis,bm}. Let $T$ and $B$ be as in Theorem~\ref{thm:main}, and suppose that the number of paths depends only on $i+j$. We have $m=2n$, and $n\ge1$. We call a set $A\subseteq\{1,\dots,2n\}$ \emph{tight} if $|A|=2r(A)$.

\begin{lemma}\label{lem:tight}
\begin{enumerate}
\item[(a)] We have $|A|\le2r(A)$ for all $A\subseteq\{1,\dots,2n\}$.
\item[(b)] For $0\le k\le n$ there is exactly one tight set $D_k$ of rank $k$, and $D_0\subset D_1\subset\dots\subset D_n$.
\end{enumerate}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:N}, $N(a,c)$ is $0$ for $a+c>n$, it is $1$ for $a+c=n$, and it is $2n$ for $a+c=n-1$. The first statement gives (a), and the second statement gives the first part of (b). By the third statement there are $2n$ sets of rank $k+1$ with $2k+1$ elements for $0\le k<n$.

Let $0\le k<n$. For $x\in D_{k+1}$ and $y\notin D_k$ the sets $D_{k+1}\setminus\{x\}$ and $D_k\cup\{y\}$ have $2k+1$ elements. Their rank is at most $k+1$, and by (a) it is equal to $k+1$. These are $2k+2$ and $2n-2k$ sets. Since there are only $2n$ sets of this kind, there are $x$ and $y$ with $D_{k+1}\setminus\{x\}=D_k\cup\{y\}$. So $D_k\subset D_{k+1}$.
\end{proof}

Let $\hT(i)$ and $\hB(i)$ be the numbers of $N$ steps among the first $i$ steps of $T$ and $B$. A path that starts with the first $i$ steps of $T$ has the maximal number of $N$ steps there, and a path that ends with the last steps of $B$ has the maximal number of $N$ steps at the end. So
\begin{equation}\label{eq:ends}
 r(\{1,\dots,i\})=\hT(i),\qquad r(\{i+1,\dots,2n\})=n-\hB(i),
\end{equation}
and Lemma~\ref{lem:tight}(a) gives
\begin{equation}\label{eq:half}
 \hB(i)\le i/2\le\hT(i)\qquad(0\le i\le2n).
\end{equation}

\begin{lemma}\label{lem:squeeze}
Let $0\le k<n$. Suppose that $\hT(2k)=k$ and $D_{k+1}=\{1,\dots,2k\}\cup\{e,f\}$ with $2k<e<f$. Then $\hT(f)\le\max(k,\hB(e-1))+1$.
\end{lemma}
\begin{proof}
Suppose that $\hT(f)\ge\max(k,\hB(e-1))+2$. We construct a path $P$. It follows $T$ for $2k$ steps, up to the height $k$. In the remaining steps, up to the last one, it goes east whenever this is possible without crossing $B$, except that the steps $e$ and $f$ are $N$ steps. We have to show that these two steps do not cross $T$. The height of $P$ after $e-1$ steps is $\max(k,\hB(e-1))$. By \eqref{eq:half} we have $\hT(e)\ge(2k+1)/2$, so $\hT(e)\ge k+1$. Since $T$ and $B$ do not touch after $e<2n$ steps, we have $\hT(e)\ge\hB(e)+1\ge\hB(e-1)+1$. So the step $e$ is possible. The height after $f-1$ steps is the maximum of $\max(k,\hB(e-1))+1$ and $\hB(f-1)$. By assumption the first number is less than $\hT(f)$. The second number is also less than $\hT(f)$. For $f<2n$ this follows as above, and for $f=2n$ it follows from $\hB(2n-1)\le n-\frac12$. So the step $f$ is possible, too. The path $P$ has $k+2$ of its $N$ steps in $D_{k+1}$, but $r(D_{k+1})=k+1$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:stair}
We have $T=(NE)^n$ or $B=(EN)^n$.
\end{lemma}
\begin{proof}
Let $D_1=\{e,f\}$ with $e<f$. Lemma~\ref{lem:squeeze} with $k=0$ and \eqref{eq:half} give
\[
 \frac f2\le\hT(f)\le\hB(e-1)+1\le\frac{e-1}2+1=\frac{e+1}2\le\frac f2.
\]
So we have equality everywhere, and by \eqref{eq:ends} the sets $\{1,\dots,f\}$ and $\{e,\dots,2n\}$ are tight. By Lemma~\ref{lem:tight}(b) one of them contains the other one. So $e=1$ or $f=2n$, and since $f=e+1$, we have $D_1=\{1,2\}$ or $D_1=\{2n-1,2n\}$. The rotation by $180^\circ$ replaces $T$ and $B$ by the reversals of $B$ and $T$, and it maps the tight sets to the tight sets. So it is sufficient to prove that $T=(NE)^n$ if $D_1=\{1,2\}$.

We show by induction that $D_k=\{1,\dots,2k\}$ and $\hT(2k)=k$ for $0\le k\le n$. For $k=0$ this is trivial, and for $k=1$ it follows from \eqref{eq:ends}. Let $1\le k<n$, and suppose that the statement is true for $k$. Then $D_{k+1}=\{1,\dots,2k\}\cup\{e,f\}$ with $2k<e<f$. If $\hB(e-1)=(e-1)/2$, then $\{e,\dots,2n\}$ is tight and has positive rank, so by Lemma~\ref{lem:tight}(b) it contains $D_1=\{1,2\}$, which is false. So $\hB(e-1)<(e-1)/2$. If $\hB(e-1)>k$, then Lemma~\ref{lem:squeeze} gives $f\le2\hT(f)\le2\hB(e-1)+2<e+1$, which is false. So $f\le2\hT(f)\le2k+2$. Hence $e=2k+1$, $f=2k+2$, and $\hT(f)=k+1$.

By \eqref{eq:half} we also have $\hT(2k+1)\ge k+1$ for $0\le k<n$. So $T=(NE)^n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, only if]
By \eqref{eq:rank} with $X=Y=0$ the number of paths is $N(0,0)$, which is determined by $n$ according to Lemma~\ref{lem:N}. If $T=(NE)^n$, then $\PP(T,B)$ is a subset of $\PP((NE)^n,E^nN^n)$. By the \emph{if} part, the pair $((NE)^n,E^nN^n)$ has the property in Theorem~\ref{thm:main}, so the two sets have the same number of elements. So they are equal, and $B=E^nN^n$. If $B=(EN)^n$, then the reflection in the line $y=x$ gives $T=N^nE^n$.
\end{proof}

\section{The formal proof}\label{sec:lean}
The Lean files are in the public repository \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit \texttt{f7c840cec93b280dc47b4986055e10cb94c8a2ab}. They were compiled with Lean \texttt{v4.36.0} and Mathlib \texttt{v4.36.0} \cite{lean,mathlib}. A path is given by the set of the positions of its $N$ steps, where the positions start with $0$. Theorem~\ref{thm:main} is the following theorem, with some symbols written in ASCII.
{\small
\begin{verbatim}
structure Region (m : Nat) (T B : Finset Nat) : Prop where
  subT : T <= range m
  subB : B <= range m
  card : T.card = B.card
  lt : forall i, 0 < i -> i < m -> ht B i < ht T i

def SumOnly (m : Nat) (T B : Finset Nat) : Prop :=
  forall i j i' j', i + j = i' + j' ->
    cnt m T B (fun P => ec m P B) (fun P => nc m P T) i j =
      cnt m T B (fun P => ec m P B) (fun P => nc m P T) i' j'

theorem sumOnly_iff {m : Nat} (hR : Region m T B) : SumOnly m T B <->
    exists n, m = 2 * n /\
      (T = range n /\ B = odds n \/ T = evens n /\ B = low n)
\end{verbatim}
}
Here \texttt{ht S i} is the height after $i$ steps, \texttt{cnt m T B f g i j} is the number of paths $P\in\PP(T,B)$ with $f(P)=i$ and $g(P)=j$, and \texttt{ec} and \texttt{nc} are the numbers of common $E$ steps and common $N$ steps of two paths. The sets \texttt{range n}, \texttt{odds n}, \texttt{evens n}, and \texttt{low n} are the paths $N^nE^n$, $(EN)^n$, $(NE)^n$, and $E^nN^n$.

The formal proof follows Section~\ref{sec:proof}. It does not use matroids. Equation~\eqref{eq:rank} is the theorem \path{contact_formula}, which is proved by means of the recursion for weighted paths, and the \emph{if} part is the theorem \path{sumOnly_low}, which is also proved by induction along this recursion. Lemma~\ref{lem:stair} is \path{Extremal.staircase}. The two theorems of \cite{er} that are quoted in the introduction are also proved for boundaries that touch only at their ends (\path{cnt_top_bot} and \path{cnt_top_right}). The file \path{Check/Contacts.lean} prints the axioms: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

We searched for earlier proofs on 25 December 2026 (arXiv, Zenodo, GitHub, and the web) and did not find any. We also searched the texts of the papers that cite \cite{er} according to OpenAlex, and none of them treats Conjecture~6.6 or Conjecture~6.7.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}